\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,mathrsfs,microtype}
\usepackage[margin=1.13in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Yan-cheng Lin},pdfdisplaydoctitle=true,pdftitle={Completing Two Rows or Two Columns of a Rainbow Tree Array}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Completing Rainbow Tree Arrays]{Completing Two Rows or Two Columns of a Rainbow Tree Array}
\author{Yan-cheng Lin}
\address{Anhui University of Chinese Medicine, China (present affiliation)}
\email{lin522026298@outlook.com}
\urladdr{https://orcid.org/0009-0000-8474-1268}
\date{December 13, 2026}
\begin{document}
\begin{abstract}
Arrange $n$ spanning trees on $n+1$ vertices as the rows of a square
array. We prove that deciding whether the columns can all be made
spanning trees is NP-complete when only two rows may be permuted.
This holds after a single edge replacement in a previously valid
array, with just one column deficient by one in rank. We also prove
NP-completeness when $n-2$ completed columns must be retained. In the
latter construction the fixed columns are copies of one star, the
input trees have diameter at most four, and a complete solution with
the columns unfixed is supplied.
\end{abstract}
\maketitle

\section{Two completion problems}

Take $n$ spanning trees on a common set of $n+1$ vertices. Colour the
edges of the $i$th tree with colour $i$, keeping separate labels on
all edge occurrences. Write the trees as rows of an $n\times n$ array.
A \emph{solution} orders each row so that every column is a spanning
tree. Its columns are automatically rainbow, meaning that they use
each colour once. The graphic case of Rota's basis conjecture asks
for such an array with all rows free to move.

Two natural ways to preserve part of a solution lead to different
problems. In the first, only two colours may move, but their edges
may move to any column. In the second, every colour may move, but
only in the last two columns. Both problems already capture Boolean
satisfiability. All graphs in this paper are undirected. Parallel
edges of different labels are allowed. The rank of an edge set is
the size of a largest forest in it.

\begin{theorem}[Two rows]\label{th:rows}
Given an array of input trees and two distinguished rows, deciding
whether permutations of those two rows alone can produce a solution
is NP-complete. The following additional data can all be required.
\begin{enumerate}
\item The array was a solution before one specified edge of a
distinguished row was replaced. The replacement leaves that row a
tree. In the updated array exactly one column has rank $n-1$ and
the others have rank $n$.
\item In each column, either distinguished edge by itself increases
the rank of the $n-2$ fixed edges.
\item A partition into trees respecting all fixed cells is given
when the two distinguished colours may be pooled.
\end{enumerate}
\end{theorem}

\begin{theorem}[Two columns]\label{th:columns}
Given $n-2$ disjoint rainbow spanning trees as prescribed columns,
deciding whether the remaining labels can form two more rainbow
spanning trees is NP-complete. This holds with all of the following
restrictions.
\begin{enumerate}
\item The prescribed columns are copies of one star. Every input
tree has diameter at most four.
\item A partition of the remaining edges into two spanning trees
is given. Exactly two colours are exceptional. One occurs twice
in the first tree and the other twice in the second. Every other
colour occurs once in each.
\item A solution using the same input trees, with no columns
prescribed, is given.
\end{enumerate}
\end{theorem}

The last condition of Theorem~\ref{th:columns} isolates the cost of
keeping the prescribed trees. If they may be changed, the supplied
solution already suffices. In both theorems the specified conditions
and witnesses can be checked in polynomial time. We reject malformed
instances. A certificate consists of the row permutations. To verify a column,
one may root its proposed tree, record a parent edge and a depth at
each nonroot vertex, and check that depth decreases along every
parent edge. With $n$ edges on $n+1$ vertices, connectivity suffices.

The two-column problem is closely related to earlier hardness results.
B\'erczi, Cs\'aji and Kir\'aly~\cite[Theorem~1]{BCK} proved that
deciding whether a graph decomposes into two rainbow spanning trees
is NP-complete even if it decomposes into two ordinary spanning trees
and each colour occurs twice. H\"orsch, Kaiser and Kriesell~\cite{HKK}
proved hardness of rainbow factorization for every fixed number of
trees at least two. In Section~\ref{sec:cols} we adapt the construction
of \cite{BCK} to obtain the extra witnesses in
Theorem~\ref{th:columns}. The two-row problem uses a different
mechanism. Each column reduces to a choice of two links between three
components. A variable determines which of two matchings supplies the
first link, and a clause determines the second.

Both reductions start from 3-SAT with three distinct variables in
each clause~\cite{Tovey}. We may assume that the input has at least one
clause and no unused variables. Occurrences in the auxiliary formulas
are always indexed separately, including repetitions in a single clause.

\section{Two rows after one edge replacement}

\subsection{An assignment with one defective clause}

Write $E(a,b,c)$ for the constraint that exactly one of its three
literal positions is true. From a 3-SAT formula we construct an
equivalent satisfiability instance of $E$ with a known assignment
violating only one clause.

Introduce a variable $y$ and adjoin $\neg y$ to each original clause.
For each resulting four-term disjunction with literals $L_0=\neg y$,
$L_1,L_2,L_3$, introduce private variables $p_0,p_1,p_2,p_3,u$ and
$w_0,\ldots,w_3$. Use
\[
 E(p_0,p_1,u),\qquad E(\neg u,p_2,p_3),\qquad
 E(p_j,\neg L_j,w_j)\quad(0\le j\le3).
\]
The first two constraints select exactly one $p_j$. The remaining
ones can be satisfied precisely when the selected literal is true.
Add the clause $E(y,f,f)$ with $f$ new. It forces $f=0$ and $y=1$,
so a solution exists exactly when the original formula is satisfiable.
For each variable $x$, including $y$ and $f$, add $E(x,\neg x,f)$.
This ensures at least three occurrences per variable and preserves
satisfiability. With $y=f=0$ we can select $p_0$ in each group.
This gives a known assignment in which the three positions of
$E(y,f,f)$ are false and every other clause has exactly one true
position.

\subsection{Encoding the variables and clauses}

Let $s$ be the number of occurrence positions in this formula.
Fix a cyclic order on the occurrences of each variable, placing
the two $f$ positions of the defective clause consecutively in their
written order. Write $i^+$ for the next position of the same variable.
Set $d=4s$ and $n=d+2$. The vertex set consists of three vertices
$z,\alpha,\beta$ and $d$ further vertices
\[
 a_1,\ldots,a_s,\quad b_1,\ldots,b_s,\quad u_1,\ldots,u_{2s}.
\]
The two movable rows $A,B$ are the following trees, with one edge
for each allowed index in the first three groups.
\[
\begin{array}{c|c|c|c|c}
 &\text{occurrence edges}&\multicolumn{2}{c|}{\text{other leaf edges}}
 &\text{central edges}\\ \hline
 A & za_i &\beta b_i&\beta u_j&z\alpha,\ z\beta\\
 B & zb_i &\alpha a_i&\alpha u_j&z\alpha,\ z\beta
\end{array}
\]
The central edges connect the three central vertices, and each
remaining vertex attaches once in each row.

We first describe the fixed edges within a column. We will partition
them into the $d$ fixed rows below. There are $s$ occurrence columns,
$3s$ auxiliary columns and two final columns. In each occurrence
column every leaf has one edge to $z,\alpha$ or $\beta$. Thus there
are three components. A movable edge $zx$ with $x$ a leaf is a loop
after contraction if $x$ is attached to $z$. Otherwise it joins $z$
to $\alpha$ or $\beta$ in the contraction. Call these two types
$\alpha$ and $\beta$. Two such edges complete the column to a tree
exactly when both are nonloops and their types differ.

In column $i$, attach the leaves as follows.
\begin{itemize}
\item Only $a_i$ and $a_{i^+}$ among the $a$-leaves attach away from
$z$. The first corresponds to setting the variable of position $i$
to zero and the second to setting it to one. Attach each to $\alpha$
if its assignment makes the literal at $i$ false, and to $\beta$
if it makes the literal true.
\item For the clause containing $i$, designate one of its three
$b$-leaves. In each of the three columns of the clause, attach that
leaf to $\alpha$ and the other two to $\beta$. All other $b$-leaves
attach to $z$.
\item Every $u$-leaf attaches to $z$.
\end{itemize}

Suppose for the moment that all occurrence edges of $A$ and $B$
must be used in these columns. In $A$, each variable has just two
possible matchings. If a column takes its successor's edge, the
next column must do the same, and this propagates around the cycle.
Otherwise every column takes its own edge. These matchings give the
truth assignment. In $B$ the three edges of each clause may be
permuted among its three columns. The unique type-$\alpha$ edge must
go to a true position and the other two edges to false positions.
The resulting condition is exactly $E$.

\subsection{Realizing the fixed rows as trees}

We now ensure that no occurrence edge can leave the occurrence
columns, while making the fixed rows themselves spanning trees.
Index the leaves and the fixed rows by
$\mathbb Z/s\mathbb Z\times\mathbb Z/4\mathbb Z$. The four blocks
of leaves are the $a$-leaves, the $b$-leaves and the two halves
of the $u$-leaves, in that order. Index the first $d$ columns by
the same group, using block zero for the occurrence columns.
In column $t$, give row $j$ the edge at leaf $j+t$. Thus each
fixed row sees each leaf exactly once.

In all but four auxiliary columns every leaf attaches to $z$. In the four exceptional columns the $a$- and $b$-leaves still attach to $z$.
Choose two distinct indices $p,q$ modulo $s$. Attach all $u$-leaves
to $\alpha$ in columns $(p,1),(p,3)$ and to $\beta$ in columns
$(q,1),(q,3)$. For any fixed row, the leaves in the first pair
of columns lie two blocks apart, so exactly one is a $u$-leaf.
The same holds for the second pair. Consequently the three components
of every fixed row all meet
\[
 V_0=\{z\}\cup\{\text{all leaves}\}.
\]

In each of the final two columns, choose the fixed edges inside $V_0$
to give a tree on $V_0$ and to complete every fixed row to a tree
on the full vertex set. Here is a greedy construction. Fill the two
columns one after the other. Before the next insertion, the current
row has at least two components, all meeting $V_0$. The current column
is a forest on $V_0$ with fewer than $d$ edges. For any two partitions
of a set, each into at least two nonempty parts, there is a pair
separated in both. Indeed, take a pair separated in the first.
If it lies in one part of the second, take a third point outside that
part and pair it with a member of the first pair in a different
first part. Insert an edge joining a pair separated in both component
partitions. This preserves acyclicity twice and proves the assertion.

In every auxiliary or final column all occurrence edges contract to
loops. There are exactly $s$ occurrence edges in each movable row and
exactly $s$ occurrence columns. Thus the restriction used in the
previous subsection is forced, although every entry of both rows is
free to move.

Conversely, after satisfying the occurrence columns, place the
central edges crosswise in the two final columns, each receiving
one copy of $z\alpha$ and one of $z\beta$. On the four exceptional
auxiliary columns place four of the edges $\beta b_i$ of $A$ and
four of the edges $\alpha a_i$ of $B$, one from each row per column.
There are enough since $s\ge4$. Distribute the remaining leaf edges
of each row arbitrarily over the other auxiliary columns. Every pair
of inserted edges joins $z$ to the two different remaining components
after contraction. This proves equivalence with satisfiability.

\subsection{The supplied array and the previous solution}

Use the known assignment with $y=f=0$. In the defective clause let
$j,i$ be the first and second $f$ positions, so $j^+=i$. Place
the designated type-$\alpha$ edge of $B$ at $i$. All columns are
trees except $i$, where $za_i$ and the edge of $B$ both have type
$\alpha$. The column has rank $n-1$, and either inserted edge alone
increases the rank of the fixed forest. If colours may be pooled,
exchange $za_i$ with the type-$\beta$ edge of $B$ at $j$. In column
$j$ the imported edge $za_i$ has type $\beta$, because $i=j^+$ and
the literal at $j$ is positive. In column $i$ the imported $B$-edge
also has type $\beta$. Thus both columns are now trees.

Finally, in the original defective array replace $za_i$ at $i$
by $\beta a_i$. The leaf $a_i$ now attaches to $\beta$ in row $A$,
so the row remains a tree. In column $i$ this edge joins the
$\beta$-component to the $\alpha$-component, completing a tree.
This gives the previous solution required in Theorem~\ref{th:rows}.
The update from that solution is the single change $\beta a_i\to za_i$.
For an input with $v$ variables and $c$ clauses we obtain
$v+15c+3$ exact-one clauses, so $n=12v+180c+38$.
The greedy steps can scan all vertex pairs and test component
membership. All choices take polynomial time, proving Theorem~\ref{th:rows}.

\section{Prescribing all but two columns}\label{sec:cols}

\subsection{A two-colouring instance}

A triple of Boolean values satisfies $\operatorname{NAE}$ if they are
not all equal. We first construct a list of triples of variables,
with no signs, and a known colouring satisfying every triple but one.
A colouring satisfying all triples will encode a solution to the
original 3-SAT instance.

Introduce a selector $s$. Replace each original clause $a\vee b\vee c$
by the two clauses
\[
 (s\vee a\vee y),\qquad(\neg y\vee b\vee c)
\]
with a private $y$. For $s=0$ these are equivalent to the original
clause after existentially quantifying $y$. For $s=1$ take $y=0$.
Use a common reference variable $f$. Replace each resulting disjunction
$u\vee v\vee w$ by
\[
 \operatorname{NAE}(u,v,z),\qquad
 \operatorname{NAE}(\neg z,w,f)
\]
with fresh $z$. When $f=0$, the first constraint forces $z=1$ if
$u=v=0$, in which case $w$ must be true. In every other satisfying
case $z=0$ works.

For each variable $x$ introduce a separate name $\widehat x$ for its
negation, enforced by $\operatorname{NAE}(x,x,\widehat x)$. Replace
all negations with these names. Duplicate all triples constructed so
far as separately indexed triples to ensure that every variable occurs
at least twice. Add the single marked triple
$\operatorname{NAE}(\widehat s,f,f)$. Complementing all values allows
us to assume $f=0$. The marked triple then forces $s=0$, proving the
desired equivalence. Taking $s=1$ and $f=0$ gives the required known
colouring. Repeated variables present no difficulty in the graph below,
where each position has its own vertices.

\subsection{From triples to two trees}

We describe the variant of the construction of B\'erczi, Cs\'aji
and Kir\'aly~\cite[Section~3]{BCK} needed here. We use a common root,
allow variable occurrence lists of varying lengths, and keep track
of both the exceptional triple and the edge directions needed later.
Let $k$ be the number of triples. For each of the $3k$ positions
$i$, make a copy of $K_4$ on vertices $r,v_i,w_i,z_i$, sharing only
$r$ with the other copies. For each triple make a triangle on three
new vertices $c_i$, one for each position, and add the attachments
$z_ic_i$. Write $i^+$ for the cyclic successor among occurrences
of the same variable, and $i'$ for the cyclic successor within the
triple. The four colour classes introduced at $i$ are
\begin{equation}\label{eq:classes}
 \{w_iz_i,z_ic_i\},\quad \{v_iz_i,rv_{i^+}\},\quad
 \{rz_i,v_iw_i\},\quad \{rw_i,c_ic_{i'}\}.
\end{equation}
These classes partition the edges. There are $12k$ nonroot vertices,
$12k$ colours and $24k$ edges.

\begin{lemma}
The graph partitions into two rainbow spanning trees if and only if
the triples admit a colouring satisfying every $\operatorname{NAE}$
constraint. Moreover we can always supply a partition into two trees
with just the colour defects in Theorem~\ref{th:columns}(2).
\end{lemma}
\begin{proof}
In a partition into two spanning trees each side takes three edges of
each $K_4$, since a forest on four vertices has at most three edges.
Each local tree is a path, since a star would leave a triangle.
Suppress the index $i$ and examine one side. Splitting the pair
$\{rz,vw\}$ leaves precisely the four choices
\[
 \{rv,rz,wz\},\quad \{rv,vw,wz\},\quad
 \{rw,rz,vz\},\quad \{rw,vw,vz\}.
\]
Thus $rv$ and $wz$ lie on the same side and $vz$ on the other.
The second pair of \eqref{eq:classes} propagates the side of $rv$
around the occurrence list of each variable. The first pair puts
all attachments of that variable on the opposite side. Both trees
must reach every triple, so the attachment sides give an
$\operatorname{NAE}$ colouring.

Conversely, given a colouring, put each attachment on the side
of its variable, together with $rw,rz,vz$ in that occurrence.
Put $rv,vw,wz$ and the edge $c_ic_{i'}$ on the other side.
This splits every colour pair. In a nonmonochromatic triple, each
side is a forest on the three triangle vertices with one attachment
per component. Indeed, from a vertex without an attachment follow
the cyclic edges until reaching one with an attachment. This gives
two spanning trees if all constraints hold.

For the known colouring, at the marked triple one side receives all
three attachments and the other receives the triangle. Exchange
one attachment with the triangle edge leaving its endpoint $c_i$.
The first side reconnects $c_i$ through its successor, and the
second has a path with one attachment. The two exchanged edges have
different colours, producing precisely the stated defects.
\end{proof}

\subsection{Completing the input rows and exhibiting an unrestricted solution}

Orient the edges incident with $r$ away from $r$, the local
triangles as $v_i\to w_i\to z_i\to v_i$, the attachments toward
$c_i$, and the clause triangles cyclically. Every nonroot vertex has
indegree two. The two edges of each colour have different heads.
For the second pair in \eqref{eq:classes} this uses $i^+\ne i$.

Adjoin vertices $h,p$ and two new colours. Give each new colour
one copy of $h\to r$ and one copy of $r\to p$. Put $n=12k+2$.
There are $n$ colours, and each of the $n$ vertices other than $h$
is the head of two edges. For each colour add a new edge $h\to x$
at every head $x$ missing in that colour. The colour now has one
edge entering each vertex other than $h$. At most two of its edges
start away from $h$, and these cannot form a directed two-cycle.
Following incoming edges backwards therefore leads to $h$ from
every vertex. The two edges away from $h$ can extend two branches by one
edge each or one branch by two edges. Either way the tree has diameter
at most four.

The added edges form an $(n-2)$-regular bipartite graph between colours
and heads. Its decomposition into perfect matchings gives the prescribed
$n-2$ rainbow stars. Each of the two remaining trees must use one
copy of $hr$ and one of $rp$, since otherwise $h$ or $p$ is isolated.
Taking these crosswise between the two new colours preserves the
colour counts. Deleting the pendant vertices recovers precisely the
two-tree decision problem of the lemma. Its supplied near-rainbow
partition extends in the same way.

It remains to give a complete solution when all columns may move.
Identify the heads and the column indices with $\mathbb Z/n\mathbb Z$.
Choose a bijection assigning a shift $s_a$ to each colour $a$.
Send the edge of colour $a$ entering $x$ to column $x+s_a$.
Each column receives one edge of every colour and one edge entering
every head. It is a tree if it has no directed cycle. The only
possible directed cycles are the $3k$ local triangles and the $k$
clause triangles, since edges between these groups only go towards
the clauses.

Each old colour occurs on exactly one edge of these triangles.
Indeed, in the order of \eqref{eq:classes}, the four colours at
position $i$ occur on $w_i z_i$, $z_i v_i$, $v_i w_i$ and
$c_i c_{i'}$, respectively. Thus the triangles use disjoint sets
of colours.

Start with any bijection between colours and shifts. In each triangle,
list the three edges in cyclic order. If the first two edges lie in
the same column, interchange the shifts of the second and third
colours. The second edge changes column because the shifts are
distinct. The first edge stays in place, and the interchange affects
no other triangle. One pass through the triangles therefore leaves
every column free of directed cycles. The reduction uses $2v+14c+5$ triples for $v$ variables and $c$
clauses, so $n=24v+168c+62$. Repeated bipartite matching produces
the prescribed stars in polynomial time, and the shifts take one
pass through the triangles. This proves Theorem~\ref{th:columns}.

\par\medskip\begingroup\hyphenpenalty=10000\noindent\textbf{AI assistance.} GPT-series agents (OpenAI Codex) provided assistance. The author is responsible for the manuscript and accompanying code.\par\endgroup

\end{document}